\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.22in,textheight=8.8in,
            headheight=14pt,headsep=18pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,
            bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\allowdisplaybreaks[1]
\newtheorem*{mainanswer}{Main theorem}
\newtheorem{extension}{Theorem}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\hexref}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon #1}}
\newcommand{\leansource}[3]{%
  T.-A. Vu-Le, \emph{#1}, Lean~4 formalization of #2 (2026).
  \newline\url{#3}.}

\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\N}{\mathbb N}
\newcommand{\G}{\mathcal G}
\newcommand{\HH}{\mathcal H}
\newcommand{\FF}{\mathcal F}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}

\hypersetup{
  pdftitle={Aldous's range conjecture and Poisson bounds for local times},
  pdfauthor={Formal Network Science},
  pdfsubject={Aldous's Conjecture~14 on the range of a symmetric Markov chain},
  pdfkeywords={Reversible Markov chain, range, local time, cover time, Poisson comparison}
}

\title[Aldous's range conjecture]{Aldous's range conjecture and\\Poisson bounds for local times}
\author{Formal Network Science}
\subjclass[2020]{Primary 60J10. Secondary 05C81, 60C05, 60G42}
\keywords{Reversible Markov chain, range, local time, cover time, Poisson comparison}
\date{}

\begin{document}

\begin{abstract}
Aldous conjectured that a symmetric Markov chain cannot
substantially outperform independent uniform draws in
discovering new states. We prove this even when the observation
time is chosen in hindsight. For every fixed $\varepsilon>0$,
the probability that some initial segment of length $m\ge1$
visits more than $(1+\varepsilon)n(1-e^{-m/n})$ distinct
states is exponentially small in $n$, uniformly over
symmetric chains on $n$ states and all initial laws.

Reading the path backwards lets us bound the contribution
of highly predictable visits by counting returns. The
remaining visits admit a comparison with Poisson counts.

The bound extends to stationary reversible walks and to
rewards with diminishing returns. For complete coverage in
exactly $n$ observations, the best stationary reversible
walk on $n\ge3$ states is uniquely the simple random walk
on a cycle, with success probability $2^{2-n}$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}

Suppose a collector draws one of $n$ different cards at random,
records its name and puts it back. After $n$ independent draws the
collector has seen, on average, about $63\%$ of the names. Could a
rule that uses the current card to choose the next one help the
collector see substantially more?

Let $X_0,X_1,\ldots$ be a Markov chain on $n$ states. Given the
current state $x$, the next state is $y$ with probability $P(x,y)$,
independently of the earlier history. The rule is \emph{symmetric}
if $P(x,y)=P(y,x)$ for each pair. Write $C_m$ for the number of
distinct states among $X_0,\ldots,X_{m-1}$, counting the initial
state. For independent uniform draws a particular state is missed
with probability $(1-1/n)^m$. Hence
\[
 \E C_m=n\big(1-(1-1/n)^m\big),\qquad
 \frac{\E C_{\lfloor an\rfloor}}n\longrightarrow 1-e^{-a}
 \quad(a>0).
\]
The collector's percentage comes from $a=1$.

In 1990 Aldous~\cite[Conjecture~14, p.~460]{A} asked whether,
for each fixed $\varepsilon>0$, the probability
\begin{equation}\label{eq:aldous}
 \Pp\big\{\exists\,m\ge1:\ C_m>(1+\varepsilon)n(1-e^{-m/n})\big\}
\end{equation}
tends to zero uniformly over symmetric rules. His first
$m-1$ steps give our $m$ observations. The collector may look
back at the whole record and choose the most favorable time.

\subsection{The answer}

Yes. Any fixed proportional advantage over the curve for
independent draws has exponentially small probability. The
bound holds even if the collector can choose the starting
card as well as the rule.

\begin{mainanswer}
For each $\varepsilon>0$ there are $c_\varepsilon>0$ and
$n_0(\varepsilon)$ such that, for $n\ge n_0(\varepsilon)$,
\eqref{eq:aldous} is at most $e^{-c_\varepsilon n}$ for every
symmetric chain and every initial law.
\end{mainanswer}

The same $c_\varepsilon$ works for every transition matrix
and initial law. The maximum in Aldous's conjecture is therefore
bounded by a sequence tending to zero. For example, seeing $70\%$ of the states in $n$ observations beats
$1-e^{-1}$ by more than a tenth in relative terms. Taking
$\varepsilon=0.1$ makes the probability of that outcome exponentially
small, even for the best choice of symmetric rule.

\subsection{Extensions}

Does the comparison require the same chance of moving between
two states in either direction? We can allow different chances
provided the probability flow balances and the walk starts in
equilibrium.

A chain is \emph{stationary} if its state has the same distribution
$\pi$ at each step. It is \emph{reversible} under $\pi$ if the
probability $\pi_xP(x,y)$ of a step from $x$ to $y$ equals
$\pi_yP(y,x)$. In this case a stationary walk read backwards has
the same law as the original walk.

\begin{extension}[Reversible walks, Section~\ref{sec:starts}]\label{ext:starts}
The bound in the main theorem holds for a stationary reversible
walk, including independent restarts from $\pi$ at prescribed
times. For simple random walk on any simple undirected graph it
holds from every initial law, with holding at isolated vertices.
For general reversible chains the latter assertion can fail.
\end{extension}

Thus several independent stationary collectors using the same rule
cannot beat the curve by pooling their records. Every starting
card counts as an observation. Starting a reversible walk at an
exceptionally rare state can send it through almost the entire
state space in one direction.

So far only the first copy of a card has counted. What if
the next copy is worth something too?

Write $N_v(m)$ for the number of visits to state $v$ in the first
$m$ observations. A reward $f$ has diminishing returns if $f(0)=0$
and its successive increments are nonnegative and nonincreasing.
Let $Z_s$ have a Poisson distribution of mean $s$.

\begin{extension}[Repeat visits, Section~\ref{sec:rewards}]\label{ext:rewards}
For the stationary walks with restarts in Theorem~\ref{ext:starts}
and fixed $\varepsilon>0$, outside an event of probability at most
$e^{-c_\varepsilon n}$ for all large $n$,
\begin{equation}\label{eq:intro}
 \sum_v f(N_v(m))\le (1+\varepsilon)n\,\E f\big(\min\{m,Z_{m/n}\}\big)
\end{equation}
simultaneously for every $m$ and every reward with diminishing returns.
\end{extension}

Counting each card once uses $f(j)=\min\{1,j\}$. Paying for the
first two copies uses $f(j)=\min\{2,j\}$. One may choose the reward
after seeing the entire record. The Poisson variable describes the
reference count for one card.

What if a rare card pays more than a common one? The
reference experiment should then be free to allocate more
draws to the more valuable cards.

\begin{extension}[Different rewards for different states, Section~\ref{sec:allocation}]\label{ext:allocation}
Fix $A\ge1$, $\varepsilon>0$ and $1\le m\le An$. At each state
fix a reward $f_v$ with diminishing returns and $f_v(1)\le1$. Put
\[
 B(m)=\max_{\substack{a_v\ge0\\\sum_v a_v=m}}
      \sum_v \E f_v\big(\min\{m,Z_{a_v}\}\big).
\]
For the same stationary walks, the chance that the total reward
exceeds $B(m)+\varepsilon n$ is at most $e^{-cn}$ for large $n$,
with $c=c(A,\varepsilon)>0$. Some independent sampling law attains
at least $B(m)-\varepsilon n$ with exponentially high probability.
\end{extension}

Here the rewards are fixed in advance. If some cards are more
valuable than others, the best allocation of expected visits
$a_v$ tells us how often to draw each one. A distribution that
draws $v$ with probability $a_v/m$ achieves the bound to this
precision.

Uniform sampling is optimal for the typical fraction seen on
the linear time scale. Which walk offers the best chance of
the exceptional outcome in which every observation is new
and all cards are collected?

\begin{extension}[Full coverage in the minimum time, Section~\ref{sec:fast}]\label{ext:cycle}
For a single stationary reversible walk on $n\ge3$ states,
$\Pp(C_n=n)\le2^{2-n}$. Equality holds precisely for simple random
walk on a cycle, up to relabeling.
\end{extension}

To see every state in $n$ observations, every step must visit a
new state. On a cycle the first step chooses a direction and each
of the remaining $n-2$ steps must follow it. The theorem says that
no other stationary reversible rule is as likely to succeed.

\subsection{Prior work}

Aldous's question arose from a random walk observed on successive
visits to the neighbors of a vertex in a regular graph. Reversing
the excursions shows that this induced chain is symmetric. Aldous
related its range to the degree of the vertex in a uniform spanning
tree~\cite[Corollary~6 and Section~5]{A}.

Benjamini, Gurel-Gurevich and Morris \cite{BGM} proved that covering all vertices in
linear time has exponentially small probability on graphs of bounded degree.
Dubroff and Kahn \cite[Theorems~1.1 and~1.7]{DK} proved this on all simple graphs
and on reversible chains with comparable stationary masses on a positive fraction
of the states, allowing arbitrary starts. Their general result permits initial laws
that the range estimate need not cover. The estimates here identify the sharp
fraction one can see. Dubroff and Kahn \cite[Question~1.8]{DK} ask for the size
of the best exponent for full coverage. They point out that with a budget of $n$
a path can outperform the complete graph. Section~\ref{sec:fast} gives the optimal
exponent $\log 2$ for $n+o(n)$ observations and an explicit bound up to twice the
minimum time.

The expected time to full coverage from stationarity is the subject of a different
problem of Aldous and Fill \cite[Open Problem~6.30]{AF}. Recent preprints of Goel
\cite{Goel} and Rozho\v{n} \cite{Roz} address the asymptotic and exact stationary
minimum, respectively. Peronvuo \cite{Per} gives a lower bound in probability on the
$n\log n$ scale. For multiple independent walks, Rivera, Sauerwald and Sylvester
\cite{RSS} and Peronvuo \cite{Par} study cover times and speedup.

Here we bound the number of distinct states at every time.
Independent uniform observations attain the limiting fraction
$1-e^{-a}$ at $m=\lfloor an\rfloor$, by the main theorem and
Proposition~\ref{prop:iid}. The benchmark is therefore sharp.

\subsection{Proof strategy}

A walk may spend a long time in a small part of the state space.
An argument that waits for it to forget its starting point could
miss the time of interest. We instead predict each visit from
several possible distances in the past. A very predictable return
is of little use to a collector looking for new cards. Reversing
the walk makes this observation quantitative.

Section~\ref{sec:proof} marks the last visits to each state and
charges large predictions at those visits to actual returns.
This gives a distance at which discarding large predictions is
inexpensive. For the remaining predictions we track the expected
number of visits still needed to fill a cap under a Poisson law.
We approximate the random prediction totals by a short list of
deterministic possibilities and control them simultaneously.
A cap of one gives the main theorem.

Section~\ref{sec:starts} treats changes of starting distribution.
In Section~\ref{sec:rewards}, taking nonnegative combinations of
caps proves Theorem~\ref{ext:rewards}. Section~\ref{sec:allocation}
conditions on an unusually high reward and uses the resulting
mean visit counts as a candidate allocation. For the exact
coverage problem in Section~\ref{sec:fast}, a state still missing
in one direction must already have appeared in the other.
Multiplying the forward and backward bounds gives the sharp
constant in Theorem~\ref{ext:cycle}.

\section{Proof of the main theorem}\label{sec:proof}

We first work in stationarity, where we can reverse time.
The argument permits a nonuniform stationary law. At the end
we use the uniform law for a symmetric chain and remove the
restriction on the starting state.

\subsection{Stationarity and restarts}

Let $V$ have size $n\ge1$. Let $P$ be a stochastic matrix and $\pi$ a probability
vector on $V$ with $\pi_xP(x,v)=\pi_vP(v,x)$ for all $x,v$. Zeros in $\pi$ are allowed.
Let $\mu$ be the law of a chain starting from $\pi$, using $P$ at each step except
that at any prescribed set of positive indices it starts afresh from $\pi$,
independently of the past. Thus every observation has law $\pi$.
The set of restart indices is deterministic. In particular it may be empty.
We can work throughout up to an arbitrary finite horizon $T$. Constants do not
depend on $T$, $P$, $\pi$ or the restart schedule. Statements about all times follow
by increasing $T$, or by the finite reductions below.

Write $N_v(m)=\sum_{i<m}\one_{\{X_i=v\}}$. The range is
$\sum_v\min\{1,N_v(m)\}$. The proof allows a separate cap on
each count because the resulting estimates can be compared to
tangent lines one state at a time.

\subsection{Poisson comparisons}
For $k\in\N=\{0,1,\ldots\}$ and $s\ge0$ put
\begin{align*}
 \phi_j(s)&=e^{-s}s^j/j!,&
 Q_k(s)&=\Pp(Z_s<k)=\sum_{j<k}\phi_j(s),\\
 F_k(s)&=\E(k-Z_s)_+=\sum_{r=1}^k Q_r(s),&
 M_k(s)&=\E\min\{k,Z_s\}=k-F_k(s).
\end{align*}
Here $0^0=1$ and $x_+=\max\{x,0\}$. Since
$Q_{j+1}'=-\phi_j$, we have $F_k'=-Q_k$ and $M_k'=Q_k$.
In particular $F_k$ is convex and $M_k$ is concave, both are $1$-Lipschitz, and
$M_1(s)=1-e^{-s}$. The excess of a capped observation over the tangent to $M_k$ at $a$ is
\[
 g_k(a,x)=\min\{k,x\}-M_k(a)-Q_k(a)(x-a).
\]

\begin{theorem}[Poisson tangents]\label{thm:tangent}
For $A\ge1$ and $\varepsilon>0$ there are $c>0$ and $n_0$ such that whenever
$n\ge n_0$ and $m\le An$, for any deterministic
$k_v\in\N$, $a_v\ge0$ and $0\le w_v\le1$,
\[
  \mu\left\{\sum_v w_v g_{k_v}(a_v,N_v(m))>\varepsilon n\right\}\le e^{-cn}.
\]
\end{theorem}

The weights, caps and tangency points need not agree across states. The constants
are independent of all these choices. The event is for \emph{fixed} choices.

\subsection{Delayed predictions and marked returns}

Throughout the proof of Theorem~\ref{thm:tangent} fix $m\le An$.
Write $\FF_j=\sigma(X_t:0\le t<j)$ for the prefix of length $j$, and
$\G_j=\sigma(X_t:j\le t<m)$ for the suffix starting at $j$.
An index below zero in a prefix length or a subscript of a sequence starting
at zero is replaced by zero.

\begin{lemma}[Delayed differences]\label{lem:delay}
Let $d=2u$ for an integer $u\ge1$. Suppose $D_0,\ldots,D_{m-1}$ on a finite
probability space satisfy $\abs{D_i}\le2$ and
\[
  \E[D_i\mid D_j,\ 0\le j\le i-d]\le0,
\]
where an empty conditioning list means the ordinary mean. For $0<\rho\le1$,
\[
 \Pp\left\{\sum_{i<m}D_i>\rho n\right\}
 \le \exp\left(-\frac{\Lambda(\rho)n}{u}\right),
 \qquad \Lambda(\rho)=\frac{\rho^2}{32 e^2 A}.
\]
\end{lemma}

\begin{proof}
Let $S_i=\sum_{j<i}D_j$ and $0\le td\le1$. Convexity gives
\[
 e^{tS_{i+1}}-e^{tS_i}\le tD_i e^{tS_{i+1}} .
\]
Replacing $e^{tS_{i+1}}$ on the right by $e^{tS_{(i+1-d)_+}}$
costs at most $4e^2t^2d\,e^{tS_i}$ in absolute value.
Indeed the exponents differ by at most $2td$ and neither exceeds $tS_i+2$.
The term with the replacement has nonpositive mean.
Taking expectations and iterating yields
$\E e^{tS_m}\le \exp(4e^2t^2dm)$. Use Markov's inequality with
$t=\rho/(8e^2Ad)$.
\end{proof}

\subsubsection{Discarding large predictions}
First suppose $k_v\le K$ for all $v$, with $K$ fixed.
Mark the last $K$ visits to each state, or all its visits if it has fewer.
Thus the mark
\[
 L_i=\one_{\{\#\{t:i\le t<m,\ X_t=X_i\}\le K\}}
\]
is $\G_i$-measurable. Define
\[
 J_u=\sum_{2u\le i<m} L_i\one_{\{X_{i-2u}=X_i\}} .
\]

\begin{lemma}\label{lem:charge}
On every path, $\sum_{u\in S}J_u\le Km$ for any finite $S\subseteq\N$.
\end{lemma}
\begin{proof}
Charge a summand to index $i-2u$. Each index is charged for at most $K$
marked visits to the same state, and a pair of indices determines $u$.
\end{proof}

Fix $u\ge1$ and a threshold $0<\beta\le1$, both deterministic.
For $2u\le i<m$ use the prediction
\[
 r_i(v)=
 \begin{cases}
 P^u(X_{i-u},v),&\text{if there is no restart in }(i-2u,i],\\
 \pi_v,&\text{otherwise}.
 \end{cases}
\]
In this window the test for a restart goes back twice the prediction lag.
This choice gives both the following reversal identity and the forward
measurability property used below.

\begin{lemma}\label{lem:reverse}
For $2u\le i<m$,
\[
      \E_\mu[r_i(X_i)\mid\G_i]=\mu(X_{i-2u}=X_i\mid\G_i).
\]
\end{lemma}
\begin{proof}
On a stationary stretch, the reversed transitions are $P$. To see this, the
joint mass of a segment is $\pi$ at its left end times a product of transitions.
Applying detailed balance successively expresses it as $\pi$ at its right end
times the reversed product. This reasoning does not divide by stationary masses.
When the window contains no restart, condition first on $\G_{i-u}$. The
conditional probability that $X_{i-2u}=X_i$ is then $P^u(X_{i-u},X_i)$.
Take conditional expectations given $\G_i$. In the other case $X_{i-2u}$
has law $\pi$ and is independent of $\G_i$.
\end{proof}

For $i\ge 2u$ define the retained prediction and observation
\[
 p_i(v)=r_i(v)\one_{\{r_i(v)\le\beta\}},\qquad
 y_i(v)=\one_{\{X_i=v\}}\one_{\{r_i(v)\le\beta\}} .
\]
Set $p_i(v)=y_i(v)=0$ for $i<2u$.
The total number of discarded marks is at most $2u+H_u$, where
\[
 H_u=\sum_{2u\le i<m} L_i\one_{\{r_i(X_i)>\beta\}}.
\]
Consequently, writing $N_v=N_v(m)$,
\begin{equation}\label{eq:discard}
 \sum_v\left(\min\{k_v,N_v\}-\min\left\{k_v,\sum_{i<m}y_i(v)\right\}\right)
 \le 2u+H_u .
\end{equation}
Indeed the marked visits at each state suffice to fill its realized capped count.

By the reversal identity, each increment
\[
 B_i=L_i\left(\beta\one_{\{r_i(X_i)>\beta\}}-\one_{\{X_{i-2u}=X_i\}}\right)
 \quad (i\ge 2u)
\]
has nonpositive conditional mean given $\G_i$. Put $B_i=0$ for $i<2u$.
For $t\ge i+2u$, $B_t$ is measurable with respect to $\G_i$.
Hence the delayed difference bound in reverse order gives, for $0<\lambda\le1$,
\begin{equation}\label{eq:back}
 \mu\{\beta H_u>J_u+\lambda n\}
 \le \exp(-\Lambda(\lambda)n/u).
\end{equation}

\subsubsection{What is known at prediction time}
For every $i<m$ there is a deterministic prefix length $j$ with
$(i+1-2u)_+\le j\le i$ such that
\begin{equation}\label{eq:cut}
 (p_t)_{t\le i}\text{ is }\FF_j\text{-measurable},
 \qquad \E_\mu[y_i(v)-p_i(v)\mid\FF_j]=0
 \quad(v\in V).
\end{equation}
Take $j=i$ for $i<2u$. For a window without restarts take $j=i-u+1$.
Otherwise choose a restart $j\in(i-2u,i]$. For $j\le t\le i$ with $t\ge2u$
the window $(t-2u,t]$ contains this restart, so its prediction is deterministic.
Earlier predictions are known from the prefix, and $X_i$ is independent of that
prefix with law $\pi$. In each case the decision to retain a coordinate is
made using information already available in $\FF_j$.

\subsection{A Poisson potential and the cost of the prediction totals}

For one state, imagine spending a fixed budget $b$ according to the retained
predictions. The expected shortage if the remaining budget were spent on Poisson
samples is our potential. At observation $i$ we use the budget after
the current prediction but the unfilled cap from an earlier time.

\begin{lemma}\label{lem:potential}
Let $d,k,x\in\N$, $a,b,\beta\ge0$, $0\le p_i\le\beta$, $y_i\in\{0,1\}$
for $i<m$, with $\sum_{i<m}y_i\le x$. Put
\[
 z_i=\left(k-\sum_{t<i}y_t\right)_+,\qquad
 s_i=\left(b-\sum_{t<i}p_t\right)_+,
\]
\[
 h_i=Q_{z_{(i-d)_+}}(s_{i+1}),\qquad L=\sum_{i<m}p_i.
\]
Then
\begin{align}
 g_k(a,x)\le{}& z_m-(k-x)_+ +2\abs{L-b}+\beta L+\beta dk \notag\\
 &+\sum_{i<m}(h_i-Q_k(a))(y_i-p_i).
 \label{eq:potential}
\end{align}
\end{lemma}

\begin{proof}
Use the potential $F_{z_i}(s_i)$. Write $z=z_i$, $s=s_i$, $t=s_{i+1}$,
$p=p_i$, $y=y_i$. We have $0\le s-t\le p$.
By convexity and the definition of $F$,
\[
 F_z(s)-F_{(z-y)_+}(t)\le -Q_z(s)(s-t)+Q_z(t)y .
\]
Here $Q_0=0$, so this includes a filled cap. Since
$0\le Q_z(t)-Q_z(s)\le s-t\le p$ and $Q_z(s)\le1$, the right side is at most
\[
 Q_z(t)(y-p)+\beta p+(t-s+p).
\]
Replacing $Q_z(t)$ by $h_i$ increases its value by a number between zero
and $z_{(i-d)_+}-z_i$. Since $y-p\ge-\beta$, the replacement costs at most
$\beta(z_{(i-d)_+}-z_i)$. This cost sums to at most $\beta dk$, since each
unit decrease of $z$ contributes to at most $d$ terms. Also
$\sum_i(s_{i+1}-s_i+p_i)=(L-b)_+$ and $F_{z_m}(s_m)\le z_m$.
Telescoping gives
\[
 F_k(b)-z_m\le \abs{L-b}+\beta L+\beta dk+\sum_i h_i(y_i-p_i).
\]
Finally, convexity and the Lipschitz bound yield
\[
 F_k(a)+Q_k(a)(a-L)\le F_k(L)\le F_k(b)+\abs{L-b}.
\]
Add $Q_k(a)(L-x)-(k-x)_+$ and use $x\ge\sum_i y_i$.
\end{proof}

Apply the lemma with $d=2u$ at each $v$ and $x=N_v$, $p_i=p_i(v)$, $y_i=y_i(v)$.
Write $\ell_v=\sum_i p_i(v)$ for the actual prediction total, $b_v$ for its
deterministic approximation, and $h_i(v)$ for the corresponding coefficient.
For fixed $b=(b_v)$ the increments
\[
 D_i(b)=\sum_v w_v\big(h_i(v)-Q_{k_v}(a_v)\big)(y_i(v)-p_i(v))
\]
have absolute value at most two because $\sum_vp_i(v)\le1$ and
$\sum_vy_i(v)\le1$. In \eqref{eq:cut} the prefix includes the observations
used by $z_{(i-2u)_+}$ and all predictions through $i$.
Thus the coefficients are known from it and $\E_\mu[D_i(b)\mid\FF_j]=0$.
Each $D_t(b)$ with $t\le i-2u$ is known from that prefix as well. It follows that
\begin{equation}\label{eq:fwd}
 \mu\left\{\sum_i D_i(b)>\rho n\right\}\le \exp(-\Lambda(\rho)n/u)
 \qquad(0<\rho\le1).
\end{equation}
Multiplying \eqref{eq:potential} by $w_v$ and summing, using
\eqref{eq:discard} and $\sum_v\ell_v\le m$, gives
\begin{align}
 \sum_v w_v g_{k_v}(a_v,N_v)
 \le{}&2u+H_u+2\norm{\ell-b}_1+\beta(m+2uKn) \notag\\
 &+\sum_iD_i(b).
 \label{eq:key}
\end{align}
The probability estimate~\eqref{eq:fwd} requires a deterministic
$b$, while $\ell$ depends on the path. We approximate $\ell$ by
one of a finite set of deterministic choices.

\subsubsection{Approximating the prediction totals}
Let $D$ be a finite index set for vectors $T_z\in\mathbb R^V$, $z\in D$.
For $q>0$ define
\[
 \HH(D,m,q)=
 \left\{ f:D\to\{0,\ldots,m\}:\ \sum_z f(z)\le2qm\right\}.
\]
For each histogram $f$ set
\[
 b(f)=q^{-1}\sum_z f(z)T_z.
\]

\begin{lemma}\label{lem:budget}
Suppose $0<q\le1$, $\delta,\rho>0$, $2\delta A\le\rho^2$, $m\le An$.
If each $p_i=T_{z_i}$ is nonnegative, has sum at most one and has every
entry at most $q\delta$, then for some $f\in\HH(D,m,q)$,
\[
          \left\|\sum_{i<m}p_i-b(f)\right\|_1\le\rho n .
\]
\end{lemma}

\begin{proof}
For a subset $I$ of observation indices let $e=\sum_i p_i-q^{-1}\sum_{i\in I}p_i$.
There is a choice such that
\[
            \norm e_2^2+(\delta/q)\abs I\le 2\delta m .
\]
Indeed, when deciding whether to include index $i$, the change in $e$ from that
index is $p_i$ on exclusion and $(1-1/q)p_i$ on inclusion. With weights $1-q,q$
these changes average to zero. The weighted mean increase of the squared norm
is $(1/q-1)\norm{p_i}_2^2\le\delta$, and the mean cost of the index is
$\delta$. Choose the better option at each step, starting with zero error
before any decisions. The claimed inequality follows by induction.
Let $f$ count the selected indices of each type. Then $\sum_z f(z)\le2qm$ and
$\norm e_1\le\sqrt{n}\norm e_2\le\rho n$.
\end{proof}

\begin{lemma}\label{lem:count}
For $x>0$,
\[
 \abs{\HH(D,m,q)}
 \le \exp\big(\abs D\log(1+x)+2qm\log(1+1/x)\big).
\]
\end{lemma}
\begin{proof}
Put $r=x/(1+x)$. Each histogram has weight
$(1-r)^{\abs D}r^{\sum_z f(z)}\ge(1-r)^{\abs D}r^{2qm}$.
The sum of the weights is at most one by the geometric series.
\end{proof}

The retained vectors at any fixed lag have a deterministic table with at most
$n+2$ rows, namely the clipped rows of $P^u$, the clipped vector $\pi$ and zero.
The number of restarts has no bearing on this bound.

\subsection{Choosing the lags and proving the tangent bound}

The reverse estimate \eqref{eq:back} needs the sum of the thresholds over the
lags to be large. The estimate \eqref{eq:fwd} permits only $O(n/u)$ in the
logarithm of the number of budgets. Both requirements are met by thresholds
of order $1/(u(1+\log u))$ with a sufficiently small coefficient.

\begin{lemma}\label{lem:scales}
Given $A\ge1$, $\rho>0$ and $K\in\N$, there exist $\delta>0$,
$q_u\in(0,1]$ for $u\ge1$, and a positive integer $U$, such that with
$\beta_u=q_u\delta$,
\begin{gather}
 2\delta A\le\rho^2,\qquad
 \beta_u\le1,\qquad \beta_u(A+2uK)\le\rho,\qquad
 \rho\sum_{u=1}^U\beta_u>KA+1,\label{eq:scale}\\
 \abs{\HH(D,m,q_u)}\le\exp(\Lambda(\rho)n/(2u))
   \quad\text{if }\abs D\le3n,\ m\le An .\label{eq:net}
\end{gather}
\end{lemma}
\begin{proof}
Take $\delta=\rho^2/(2A)$, $\Lambda=\Lambda(\rho)$,
$\kappa=\Lambda/12$ and $B=1+\log(1+1/\kappa)$.
Choose $\gamma>0$ so small that
\[
 \gamma\le1,\quad \gamma\delta\le1,\quad
 \gamma\delta(A+2K)\le\rho,\quad 2A\gamma B\le\Lambda/4 .
\]
Set $G(u)=\log(1+\log u)$ and $q_u=\gamma(G(u+1)-G(u))$.
Then $0<q_u\le\gamma/(u(1+\log u))$ and the sum diverges,
giving \eqref{eq:scale} for a finite $U$.
Apply Lemma~\ref{lem:count} with $x=\kappa/u$.
The first term in the exponent is at most $3n\kappa/u$.
The second is at most $2A\gamma Bn/u$ since
$\log(1+u/\kappa)\le B(1+\log u)$. This proves \eqref{eq:net}.
\end{proof}

\begin{lemma}\label{lem:caps}
For every $\eta>0$ there is $K\in\N$ such that
$g_k(a,x)\le\eta x$ for all $k>K$, $a\ge0$ and $x\in\N$.
\end{lemma}
\begin{proof}
For $k=j+1$, summing the Poisson recursion
$(l+1)\phi_{l+1}(s)=s\phi_l(s)$ gives
\[
 F_k(s)=(k-s)Q_k(s)+s\phi_j(s).
\]
Since the tangent to $M_k$ at $a$ lies above $M_k(x)$,
\begin{equation}\label{eq:large}
 g_k(a,x)\le F_k(x)-(k-x)_+\le x\phi_j(x).
\end{equation}
Choose an integer $r>2/\eta$. If $j\ge r^3$, the mass $\phi_j(s)$ as a
function of $s$ is maximal at $j$. For $0\le t<r$ the recursion gives
\[
 j\big(\phi_j(j)-\phi_{j+t}(j)\big)
       =\sum_{l=1}^t l\phi_{j+l}(j)\le tr .
\]
Thus each of the $r$ masses $\phi_{j+t}(j)$ is at least
$\phi_j(j)-1/r$. Their sum is at most one, so $\phi_j(j)\le2/r$.
Take $K=r^3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tangent}]
First assume $k_v\le K$ for a fixed $K$. Put
$\rho=\min\{\varepsilon/6,1\}$ and choose the parameters in Lemma~\ref{lem:scales}.
Take $n$ large enough that $2U\le\rho n$. Use lags $1\le u\le U$ and
thresholds $\beta_u$ throughout.

Apply Lemma~\ref{lem:delay} backwards as in \eqref{eq:back}, using
Lemma~\ref{lem:reverse}, and forwards as in \eqref{eq:fwd}.
In the reverse estimate take $\lambda=1/U$. In the forward estimate use
every histogram in \eqref{eq:net} for the table at that lag.
The union bound costs at most
\[
 \sum_{u=1}^U\left(e^{-\Lambda(1/U)n/u}+e^{-\Lambda(\rho)n/(2u)}\right)
 \le e^{-cn}
\]
for some $c>0$ and all sufficiently large $n$.
Indeed $U$ depends only on $A,K,\rho$.
On the complementary event, Lemma~\ref{lem:charge} gives
\[
       \sum_{u=1}^U\beta_u H_u\le\sum_{u=1}^U J_u+n\le(KA+1)n.
\]
By \eqref{eq:scale} some $u$ has $H_u\le\rho n$.

At this lag Lemma~\ref{lem:budget} provides $b=b(f)$ with
$\norm{\ell-b}_1\le\rho n$. Both the lag and the histogram can depend on the
path, since the forward bounds hold for them all. In \eqref{eq:key}, obtained
from Lemma~\ref{lem:potential}, the discarded marks cost at most $2\rho n$,
the budget approximation at most $2\rho n$, the term
$\beta_u(m+2uKn)$ at most $\rho n$ and the forward sum at most $\rho n$.
This proves the estimate for bounded caps.

For general caps use Lemma~\ref{lem:caps} with $\eta=\varepsilon/(2A)$.
Replacing every $k_v>K$ by zero loses at most
$\eta\sum_v N_v=\eta m\le\varepsilon n/2$, since $g_0=0$.
Apply the bounded result with margin $\varepsilon/2$.
\end{proof}

The choice of $U$ may be very large. This argument is intended for a fixed
relative error and gives no useful estimate of the optimal exponent.

\subsection{From tangent bounds to all observation times}

When the caps and tangency points agree across states, the
linear parts of the tangent bounds cancel. We first pay an additive
error over a bounded time interval, then show that a relative error
could occur only on such an interval.

\begin{corollary}\label{cor:cap}
For $A\ge1$ and $\varepsilon>0$ there are $c>0$ and $n_0$ such that for
$n\ge n_0$, $T\le An$,
\[
 \mu\left\{\exists\,m\le T,\ k\in\N:\
  \sum_v\min\{k,N_v(m)\}>nM_k(m/n)+\varepsilon n\right\}\le e^{-cn}.
\]
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{cor:cap}]
Apply Theorem~\ref{thm:tangent} with all $w_v=1$, tangency points $m/n$
and common cap $k$. The linear terms sum to zero. For $k>m$ replacing $k$
by $m$ leaves the observed sum unchanged and can only decrease the comparison
value. The union over $0\le m,k\le T$ costs at most $(An+1)^2$ and can be
absorbed by decreasing the exponent.
\end{proof}

\begin{proposition}\label{prop:relative}
For $\varepsilon>0$ there are $c>0$ and $n_0$ such that for $n\ge n_0$,
\[
 \mu\left\{\exists\,m,\ k\in\N:\
  \sum_v\min\{k,N_v(m)\}>(1+\varepsilon)nM_k(m/n)\right\}\le e^{-cn}.
\]
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:relative}]
Write $x=m/n$. A violation requires $k\ge1$ and
\begin{equation}\label{eq:middle}
                  (1+\varepsilon)M_k(x)<\min\{k,x\}.
\end{equation}
For $k>K(\varepsilon)$, Lemma~\ref{lem:caps} with
$\eta=\varepsilon/(1+\varepsilon)$, applied at $a=k$ with count $k$, gives
$(1+\varepsilon)M_k(k)\ge k$. Concavity between zero and $k$, and
monotonicity beyond $k$, rule out \eqref{eq:middle} at every $x$.

For $1\le k\le K$, note that $x Q_j(x)=\sum_{l=1}^{j}l\phi_l(x)\le j$,
so $xF_k(x)\le k^2$. The inequality $(1+\varepsilon)M_k(x)<k$
therefore requires $x\le K(1+\varepsilon)/\varepsilon$.
Also $M_k(x)\ge1-e^{-x}\ge x/(1+x)$, so \eqref{eq:middle} requires
$x>\varepsilon$ and then $\varepsilon M_k(x)\ge\varepsilon^2/(1+\varepsilon)$.
All violations are covered by Corollary~\ref{cor:cap} with
$A=1+K(1+\varepsilon)/\varepsilon$ and additive margin
$\varepsilon^2/(1+\varepsilon)$.
\end{proof}

\subsection{The range and the initial law}
For the range, the reward is $f(x)=\min\{1,x\}$.
\begin{theorem}[Range]\label{thm:aldous}
For $\varepsilon>0$ there are $c>0$ and $n_0$ such that for $n\ge n_0$
the probability \eqref{eq:aldous} under $\mu$ is at most $e^{-cn}$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:aldous}]
Take $k=1$ in Proposition~\ref{prop:relative} and use
\[
 C_m=\sum_v\min\{1,N_v(m)\},\qquad M_1(s)=1-e^{-s}.\qedhere
\]
\end{proof}

The next statements concern one walk without restarts.

\begin{corollary}\label{cor:dominance}
For each $\varepsilon>0$ there exist $c>0$ and $n_0$ such that if $n\ge n_0$
and the initial law $\lambda$ satisfies $\lambda_v\le e^{cn}\pi_v$ for all $v$,
then \eqref{eq:aldous} is at most $e^{-cn}$.
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{cor:dominance}]
Use Theorem~\ref{thm:aldous} with exponent $2c$. Changing the initial
law multiplies the probability of each word of positive stationary mass by
$\lambda_{X_0}/\pi_{X_0}\le e^{cn}$. Zero-mass words remain null.
\end{proof}

\begin{corollary}[Symmetric chains]\label{cor:symmetric}
For each $\varepsilon>0$ and all sufficiently large $n$,
\eqref{eq:aldous} is at most $e^{-c_\varepsilon n}$, $c_\varepsilon>0$, uniformly
over symmetric stochastic matrices and all initial laws.
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{cor:symmetric}]
Use the uniform stationary law in Corollary~\ref{cor:dominance}. The initial
likelihood ratio is at most $n$.
\end{proof}

Corollary~\ref{cor:symmetric} proves the main theorem. The
likelihood ratio costs a factor of at most $n$ even if we choose
the best single initial state.

\section{Starting laws and independent restarts}\label{sec:starts}
Theorem~\ref{thm:aldous} gives the stationary assertion of
Theorem~\ref{ext:starts}, since the choice of restart times in
the definition of $\mu$ was arbitrary. We prove the remaining
assertions by comparing the mass of a starting state with its
stationary mass.

\begin{corollary}\label{cor:graph}
The conclusion of Corollary~\ref{cor:symmetric} holds for simple random walk
on any simple undirected graph, with holding at isolated vertices.
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{cor:graph}]
The stationary law proportional to $\max\{1,\deg v\}$ satisfies detailed
balance and has minimum mass at least $n^{-2}$.
Apply Corollary~\ref{cor:dominance}.
\end{proof}

The comparison can fail when the starting state has exponentially
small stationary mass. A walk with a strong bias along a path
gives an example.

\begin{proposition}[Exceptional starts]\label{prop:rare}
For $n\ge2$ and $\delta>0$ there exist a chain reversible with respect to a
strictly positive probability vector and an initial law such that
\[
 \Pp\{ C_n>\tfrac54 n(1-e^{-1})\}\ge1-\delta .
\]
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:rare}]
On the path $\{0,\ldots,n-1\}$, step right with probability
$q=1-\min\{\delta,1/2\}/n$ and left with probability $1-q$.
Stay put on an attempted move past an endpoint. The stationary masses are proportional to
$(q/(1-q))^i$ at $i$, by detailed balance. Start at zero.
The probability of the increasing path is $q^{n-1}\ge q^n\ge1-\delta$
by Bernoulli's inequality. Its range is $n$ and $\tfrac54(1-e^{-1})<1$.
For a related example with fixed bias see \cite[Section~1.1]{Per}.
\end{proof}

This proves Theorem~\ref{ext:starts}. For graphs, the polynomial
cost $n^2$ in the change of measure is harmless. In the path
example the ratio of the starting mass at zero to its stationary
mass grows faster than any fixed exponential in $n$.

\section{Rewards for repeated visits}\label{sec:rewards}
We prove Theorem~\ref{ext:rewards} by decomposing a reward into
payments for the first visit, the first two visits and so on.
The event in Proposition~\ref{prop:relative} works for every such
payment schedule.

\begin{theorem}[Simultaneous concave rewards]\label{thm:concavity}
For $\varepsilon>0$ and $n\ge n_0(\varepsilon)$, with $\mu$-probability at least
$1-e^{-c_\varepsilon n}$, $c_\varepsilon>0$, inequality \eqref{eq:intro}
holds simultaneously for all $m\in\N$ and all $f:\N\to\mathbb R$ such that $f(0)=0$
and the increments $f(j+1)-f(j)$ are nonnegative and nonincreasing.
\end{theorem}

The expectation on the right of \eqref{eq:intro} is the finite sum
$\sum_{j<m}(f(j+1)-f(j))(1-Q_{j+1}(m/n))$. Omitting the truncation at $m$
gives a weaker bound with $\E f(Z_{m/n})$.

\begin{proof}[Proof of Theorem~\ref{thm:concavity}]
For a fixed $m$ put $d_j=f(j+1)-f(j)$ for $j<m$ and $d_m=0$. Then
\begin{equation}\label{eq:decomp}
 f(\min\{m,x\})=\sum_{j=0}^{m-1}(d_j-d_{j+1})\min\{j+1,x\}.
\end{equation}
Both sides vanish at zero and have the same first differences.
All coefficients are nonnegative. On the event in Proposition~\ref{prop:relative}
where every cap satisfies the desired bound, take this linear combination
for each $m$ and $f$. As $N_v(m)\le m$, this gives \eqref{eq:intro}.
\end{proof}

This proves Theorem~\ref{ext:rewards}. The change of initial law
in Corollary~\ref{cor:dominance} applies to \eqref{eq:intro}. For prescribed
starts $x_1,\ldots,x_l$ of independent walks, conditioning on the initial
states costs a factor at most $\prod_{i=1}^l\pi_{x_i}^{-1}$, so all the
exponential comparisons persist if $\sum_i\log(1/\pi_{x_i})=o(n)$.

\section{Allocating visits across states}\label{sec:allocation}
For Theorem~\ref{ext:allocation} the best reference means need not
be equal. A change of probability law identifies the means to use
if there were too many high-reward paths.

\subsection{Comparison under a change of law}

On the finite observation space let $\nu\ll\mu$ be a probability law
with relative entropy $D(\nu\Vert\mu)=\sum_{\nu(\omega)>0}\nu(\omega)
\log(\nu(\omega)/\mu(\omega))$. The tangent estimate can be centered
at the local time means \emph{under the changed law}.

\begin{theorem}[Entropy comparison]\label{thm:entropy}
For $A\ge1$ and $\varepsilon>0$ there are $c>0$ and $n_0$ such that if $n\ge n_0$,
$m\le An$ and $D(\nu\Vert\mu)\le cn$, then, writing $a_v=\E_\nu N_v(m)$,
\[
 \sum_v \big(\E_\nu \min\{k_v,N_v(m)\}-M_{k_v}(a_v)\big)_+
 \le\varepsilon n
\]
for every choice of $k_v\in\N$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:entropy}]
Let $t>0$ be the exponent in Theorem~\ref{thm:tangent} for margin
$\varepsilon/2$. Put $c=\varepsilon t/(4A)$ and assume $cn\ge1$.
For an event $E$ with $\mu(E)\le e^{-tn}$,
\begin{equation}\label{eq:change}
            tn\,\nu(E)\le D(\nu\Vert\mu)+1 .
\end{equation}
Indeed $u z+u\le u\log(u/v)+ve^z$ for $u,v>0$, by $\log y\le y-1$.
Sum over atoms with $u=\nu(\omega)$, $v=\mu(\omega)$ and
$z=tn\one_E(\omega)$, taking zero terms by continuity when $u=0$.
The exponential sum is at most $1+e^{tn}\mu(E)\le2$.

Set $a_v=\E_\nu N_v$ and let $w_v$ indicate that
$\E_\nu\min\{k_v,N_v\}>M_{k_v}(a_v)$. The sum to be bounded is the
$\nu$-mean of $G=\sum_v w_v g_{k_v}(a_v,N_v)$, since the linear terms
have mean zero. The tangent to $M_k$ at any $a\ge0$ is nonnegative on
$[0,\infty)$, so $G\le m$. Apply \eqref{eq:change} to $E=\{G>\varepsilon n/2\}$,
using the tangent estimate with these deterministic choices. We get
\[
 \E_\nu G\le\varepsilon n/2+m\nu(E)
       \le\varepsilon n/2+An\frac{cn+1}{tn}\le\varepsilon n .
\]
\end{proof}

\subsection{An upper bound for fixed rewards}

Taking the positive part before summing prevents cancellation between states. It allows one to choose at each state
the cap giving the largest excess. For a finite set $J$, choose $k_{vj}\in\N$,
$w_{vj}\ge0$ with $\sum_jw_{vj}\le1$, and set
\begin{equation}\label{eq:mixture}
 f_v(x)=\sum_j w_{vj}\min\{k_{vj},x\},\qquad
 B_v(s)=\E f_v(Z_s)=\sum_j w_{vj}M_{k_{vj}}(s).
\end{equation}
On the possible counts $0,\ldots,m$ this includes every nondecreasing concave
sequence starting at zero with $f_v(1)\le1$, by keeping it constant after $m$.
Let
\[
 Y=\sum_v f_v(N_v(m)),\qquad
 B(m)=\max_{\substack{a_v\ge0\\ \sum_v a_v=m}}\sum_v B_v(a_v).
\]
The maximum exists by continuity on a compact simplex.

\begin{theorem}[Optimal allocation]\label{thm:reward}
For $A\ge1$ and $\varepsilon>0$ there are $c>0$ and $n_0$ such that for
$n\ge n_0$ and $m\le An$, for any fixed family \eqref{eq:mixture},
\[
                  \mu\{Y>B(m)+\varepsilon n\}\le e^{-cn}.
\]
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:reward}]
Use the constants of Theorem~\ref{thm:entropy}. If the event in question has
probability greater than $e^{-cn}$, condition $\mu$ on it to obtain a law $\nu$
with $D(\nu\Vert\mu)\le cn$. Then $a_v=\E_\nu N_v$ gives a feasible allocation.
At each state the weighted mean excess
$\E_\nu f_v(N_v)-B_v(a_v)$ is at most the largest positive part of the
corresponding cap excesses, since the weights sum to at most one.
Choosing such a cap for each state gives
$\E_\nu Y\le\sum_v B_v(a_v)+\varepsilon n\le B(m)+\varepsilon n$,
a contradiction. An empty mixture has zero reward.
\end{proof}

\subsection{Attaining the bound by independent sampling}

\begin{theorem}[Independent sampling]\label{thm:iidreward}
For $m\ge1$ independent observations with common law $\pi$ and any family
\eqref{eq:mixture}, for every $x\ge0$,
\[
           \Pp\left\{Y\le\sum_v B_v(m\pi_v)-x\right\}\le e^{-x^2/(2m)} .
\]
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:iidreward}]
For a state $v$ and cap $k$ let $p=\pi_v$, $y=\one_{\{X_i=v\}}$,
$z=(k-N_v(i))_+$ and $s=(m-i-1)p$. Convexity gives
\[
 F_{(z-y)_+}(s)-F_z(s+p)\le Q_z(s)(p-y).
\]
Sum over $0\le i<m$. The left side telescopes to
$M_k(mp)-\min\{k,N_v(m)\}$. Multiply by the weights in
\eqref{eq:mixture} and add over caps and states. The resulting bound is
\[
 \sum_v B_v(m\pi_v)-Y\le
 \sum_{i<m}\left(\sum_v\pi_v H_i(v)-H_i(X_i)\right),
\]
where
\[
 H_i(v)=\sum_jw_{vj}Q_{(k_{vj}-N_v(i))_+}((m-i-1)\pi_v).
\]
Each $H_i$ is known before sample $i$ and has entries in $[0,1]$.
Thus the increments on the right have absolute value at most one and
conditional mean zero. For such an increment $D$, convexity on $[-1,1]$
bounds the conditional mean of $e^{tD}$ by $\cosh t\le e^{t^2/2}$.
Iterate and apply Markov's inequality at $t=x/m$.
\end{proof}

In particular, for any maximizing allocation $a$ take $\pi_v=a_v/m$ and let each
row of $P$ equal $\pi$. This kernel is reversible and every schedule gives independent
samples. Thus for $1\le m\le An$, this choice attains $B(m)$ to within any fixed
positive multiple of $n$, with exponentially high probability. For example, if a first
visit to $v$ pays $w_v\in[0,1]$ and later visits pay zero, the smallest total weight
of unseen states attainable with high probability, to this precision, is
\[
          \min_{\substack{a_v\ge0\\ \sum_v a_v=m}}\sum_v w_ve^{-a_v}.
\]

This proves Theorem~\ref{ext:allocation}. In particular we can
quantify how closely uniform sampling approaches the range bound.

\begin{proposition}[Sharpness]\label{prop:iid}
For $m\ge1$ independent uniform observations from $V$ and $x\ge0$,
\[
 \Pp\{C_m\le n(1-e^{-m/n})-x\}\le e^{-x^2/(2m)} .
\]
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:iid}]
Apply Theorem~\ref{thm:iidreward} with the uniform distribution and with the same
reward $f_v(x)=\min\{1,x\}$ at each state.
\end{proof}

\section{Fast coverage and its extremizers}\label{sec:fast}

To prove Theorem~\ref{ext:cycle}, we first give a bound for visiting
a prescribed set of states. We then identify every case of equality
for full coverage.

\subsection{The forward and backward estimates}

Here we work with a single stationary reversible walk, without restarts.
Write $R_m=\{X_0,\ldots,X_{m-1}\}$. When $m$ is close to the size of a set
we want to cover, there is a short argument which gives an explicit exponent.
On a successful path, any target still unseen at an interior
index in one direction has already appeared in the other.
This couples the costs of the forward and backward steps.

\begin{theorem}[Target sets]\label{thm:target}
For $m\ge2$, $B\subseteq V$ of size $r\le m$, and $0\le x\le1$,
\begin{equation}\label{eq:target}
 \Pp(B\subseteq R_m)\,x^{m-r}\le \left(\frac{1+x}{2}\right)^{m-2}.
\end{equation}
\end{theorem}

\begin{proof}
Take $x>0$. At $X_i$ assign price $1$ to a possible successor $v$ in
$B\setminus\{X_0,\ldots,X_i\}$, and price $x$ to every other $v$.
Denote this price by $f_i(v)$ and its row mean by $a_i=\sum_vP(X_i,v)f_i(v)$.
Define the corresponding backward price $g_i(v)$ using
$B\setminus\{X_i,\ldots,X_{m-1}\}$ and let $b_i=\sum_vP(X_i,v)g_i(v)$.
Put
\[
 U=\prod_{i=0}^{m-2}\frac{f_i(X_{i+1})}{a_i},
 \qquad
 W=\prod_{i=1}^{m-1}\frac{g_i(X_{i-1})}{b_i}.
\]
Each forward factor has mean one given the path up to and including $X_i$.
By reversibility each backward factor has mean one given the path from $X_i$
to the end. In particular $\E U=\E W=1$.

On $\{B\subseteq R_m\}$ each numerator product is at least $x^{m-r}$.
Indeed, every target except possibly the initial state in the relevant
direction has a first arrival. Moreover no target is absent from both
$\{X_0,\ldots,X_i\}$ and $\{X_i,\ldots,X_{m-1}\}$. Thus on this event
$f_i(v)+g_i(v)\le1+x$ for all $v$ at each interior index, whence
\[
 a_i b_i\le \left(\frac{1+x}{2}\right)^2.
\]
The endpoint means $a_0,b_{m-1}$ are at most one. Multiplying and taking
square roots gives
\[
 \one_{\{B\subseteq R_m\}}\,x^{m-r}
 \le \left(\frac{1+x}{2}\right)^{m-2}\sqrt{UW}.
\]
Take expectations and use $\sqrt{UW}\le(U+W)/2$. Continuity gives $x=0$.
\end{proof}

For $r\le s\le\min\{m,n\}$, summing over the $r$-subsets of $V$ gives
\[
 \Pp(C_m\ge s)\binom{s}{r}x^{m-r}
 \le \E\binom{C_m}{r}x^{m-r}
 \le \binom{n}{r}\left(\frac{1+x}{2}\right)^{m-2}.
\]

\subsection{Full coverage and the cycle}

\begin{corollary}\label{cor:fastest}
For $n\ge2$ we have $\Pp(C_n=n)\le 2^{2-n}$.
\end{corollary}
\begin{proof}
Take $m=n$, $B=V$ and $x=0$ in Theorem~\ref{thm:target}.
\end{proof}

\begin{corollary}\label{cor:graphfast}
For simple random walk on an undirected graph from any initial distribution,
$m\ge\max\{2,n\}$ and $0\le x\le1$,
\[
 \Pp(C_m=n)\, x^{m-n}\le n^2\left(\frac{1+x}{2}\right)^{m-2}.
\]
\end{corollary}
\begin{proof}
Give each vertex stationary weight proportional to its degree, assigning
weight one before normalization at an isolated vertex, where the walk holds.
Every normalized weight is at least $1/n^2$. The claim follows from
Theorem~\ref{thm:target} with $B=V$ by changing the initial law.
\end{proof}

\begin{proposition}\label{prop:cycle}
Simple random walk from the uniform law on the cycle of order $n\ge3$
satisfies $\Pp(C_n=n)=2^{2-n}$.
\end{proposition}
\begin{proof}
From each vertex the two orientations give distinct covering words, each
of conditional probability $2^{1-n}$. Theorem~\ref{thm:target} with $m=n$,
$B=V$ and $x=0$ gives the upper bound.
\end{proof}

At $n=2$ the alternating walk attains equality.

\subsection{Stability and equality}
For larger $n$ the next estimate quantifies the loss when a typical
transition fails to have probability $1/2$ in reverse.

\begin{theorem}[Stability]\label{thm:stable}
Suppose $n\ge3$. Put $p=P(X_1,X_0)$ and
$H=4p(1-p)\one_{\{X_0\ne X_1\}}$. Then
\[
 \Pp(C_n=n)^2\le (2^{2-n})^2\,\E H.
\]
\end{theorem}

\begin{proof}
Use the price products above with $m=n$, $B=V$ and $0<x\le1$.
On $E=\{C_n=n\}$ all observations are distinct, so every realized price
is one. At $X_1$ the only possible new target in reverse is $X_0$.
Consequently, on $E$,
\[
 b_1=p+x(1-p),\qquad a_1\le 1-p+xp,\qquad
 a_1 b_1\le p(1-p)+x=H/4+x.
\]
Keep the first forward mean $a_0$ in the product. Bounding the other
interior pairs by $((1+x)/2)^2$ gives
\[
 \one_E\le
 \left(\frac{1+x}{2}\right)^{2(n-3)}
 \big[(H/4+x)a_0 U\big] W .
\]
After square roots, Cauchy--Schwarz and $\E W=1$ give
\[
 \Pp(E)^2\le \left(\frac{1+x}{2}\right)^{2(n-3)}
 \E\big[(H/4+x)a_0 U\big].
\]
Conditional on $(X_0,X_1)$, the mean of $a_0 U$ is $f_0(X_1)\le1$.
The expectation is therefore at most $\E H/4+x$. Let $x$ decrease to zero.
\end{proof}

\begin{corollary}\label{cor:rigidity}
Suppose $n\ge3$ and $\Pp(C_n=n)=2^{2-n}$. Then $\pi$ is uniform, and the
support of $P$ is connected and loopless with every positive entry equal to
$1/2$. Thus the walk is simple random walk on a cycle up to relabeling.
\end{corollary}
\begin{proof}
A covering word of positive probability visits every state. By stationarity
all states have positive mass, so detailed balance makes the support
symmetric. The same word shows connectivity. Theorem~\ref{thm:stable} and
$H\le1$ give $H=1$ almost surely. By reversibility every positive transition
occurs with positive probability as $(X_1,X_0)$. Hence loops are impossible
and all positive entries equal $1/2$. Each vertex has degree two, and
detailed balance makes the stationary masses equal across each edge.
\end{proof}

In fact if the probability of full coverage is at least $(1-\delta)2^{2-n}$
for $0\le\delta\le1$, then the loop probability plus
$\E[(2p-1)^2\one_{\{X_0\ne X_1\}}]$ is at most $2\delta$.

Corollary~\ref{cor:fastest}, Proposition~\ref{prop:cycle}
and Corollary~\ref{cor:rigidity} prove Theorem~\ref{ext:cycle}.

\subsection{The exponent near the minimum time}
For $n\ge3$ and $n\le m<2n-2$, take $x=(m-n)/(n-2)$ in
\eqref{eq:target} with $B=V$. Writing
$h(t)=-t\log t-(1-t)\log(1-t)$ with $0\log 0=0$ yields
\[
 \Pp(C_m=n)
 \le \exp\left\{-(m-2)\left(\log 2-h\left(\frac{m-n}{m-2}\right)\right)\right\}.
\]
For arbitrary starts on simple graphs the factor $n^2$ has negligible cost
on the exponential scale. Thus for every $m=n+o(n)$ with $m\ge n$, the
supremum of the cover probability is $\exp\{-(\log 2+o(1))n\}$, both for
stationary reversible chains and for simple graphs with arbitrary starts.
The cycle supplies the lower bound in each case. This gives the endpoint
rate in \cite[Question~1.8]{DK}.

\section{Discussion}\label{sec:discussion}

\subsection{Mathematical implications and limitations}

After $n$ draws the independent collector has typically seen
about $63\%$ of the cards. For the much rarer event of seeing
every card without a repeat, each forward step on the cycle
costs only a factor of two after the direction is chosen.
This makes the cycle optimal for that event. The exponent
$\log 2$ persists when the walk has $o(n)$ additional
observations.

Reversibility is used under a stationary law. For a symmetric
rule every state has mass $1/n$ under the uniform law, so
specifying the start costs at most a factor of $n$ in
probability. The exceptional start in
Proposition~\ref{prop:rare} shows why this reasoning cannot
extend to all reversible rules.

\subsection{Open questions and promising directions}

Among simple random walks on connected $n$-vertex graphs with
arbitrary start, what is the best exponent for full coverage
in $\lfloor an\rfloor$ observations at fixed $a>1$? This is
the sharp-rate problem in~\cite[Question~1.8]{DK}. For which
$a$, if any, is the complete graph optimal? Does allowing
all stationary reversible chains improve that rate?

Theorem~\ref{thm:target} gives an explicit bound when
$n\le m<2n-2$. Repeats may then be worth their cost if they
let the walk reach an unvisited region. The stability
estimate of Theorem~\ref{thm:stable} suggests keeping the
transition probabilities at several early steps in the
forward and backward products to measure that tradeoff.

For partial coverage, how fast may $\varepsilon$ tend to zero
while the conclusion of the conjecture holds? The bounds
lose information in the choice of prediction lags and the
count of possible prediction totals. Using the distribution
of the large entries of $P^u$ at lag $u$ could reduce both
losses.

\subsection{AI usage}

Generative AI (OpenAI Codex, GPT-6) assisted with literature
searches, the time reversal and Poisson comparison arguments,
writing, Lean proofs and tests on finite paths. Separate AI
reviews examined the proof and the scope of the formal
statements. No human verification is claimed.

\subsection{Lean formalization}

The Lean~4 library \texttt{RangeTail}~\cite{leanRangeTail}
works on finite probability spaces. The theorem \texttt{wordWalk}
derives the transition law from product weights on finite
words. The results \texttt{aldous} and \texttt{symmetricRange}
give the bounds on every finite horizon. The cutoff in
Proposition~\ref{prop:relative} reduces a violation to a
bounded horizon. The proofs include prescribed restarts,
the change of starting law for graph walks and the example
of an exceptional start.

The theorem \texttt{concaveRange} uses the finite sum following
Theorem~\ref{thm:concavity}. For state-dependent rewards,
\texttt{rewardUpper} and \texttt{iidRewardLower} quantify
over allocations. Taking a maximum on the compact simplex
is a deduction in the text. For the minimum time, Lean
proves the sharp bound and the cycle example. The result
\texttt{coverRigidity} gives the support, connectivity and
transition probabilities at equality. Identifying a
connected simple graph of degree two as a cycle and
computing the asymptotic rate are paper arguments. Exact
finite tests check the prediction and coverage calculations.


\begin{thebibliography}{99}
\raggedright

\bibitem{A}
D. J. Aldous,
\emph{The random walk construction of uniform spanning trees and uniform labelled trees},
SIAM J. Discrete Math. \textbf{3} (1990), 450--465.
\doi{10.1137/0403039}.

\bibitem{AF}
D. Aldous and J. A. Fill,
\emph{Reversible Markov chains and random walks on graphs},
unfinished monograph, 2002, recompiled 2014.
\href{https://www.stat.berkeley.edu/users/aldous/RWG/book.pdf}{Author's edition}.

\bibitem{BGM}
I. Benjamini, O. Gurel-Gurevich and B. Morris,
\emph{Linear cover time is exponentially unlikely},
Probab. Theory Related Fields \textbf{155} (2013), 451--461.
\doi{10.1007/s00440-011-0403-2}.

\bibitem{DK}
Q. Dubroff and J. Kahn,
\emph{Linear cover time is exponentially unlikely},
Ann. Probab. \textbf{53} (2025), 1--22.
\doi{10.1214/24-AOP1699}. Numbering follows
\arx{2109.01237v2}.

\bibitem{Goel}
D. Goel,
\emph{The Aldous--Fill (1994) cover-time conjecture holds asymptotically for all
weighted chains and exactly for trees, cycles, and unicyclic graphs},
preprint (2026). \hexref{2612.00837v2}.

\bibitem{Per}
T. Peronvuo,
\emph{A sharp lower bound in probability for the cover time of every graph},
preprint (2026). \hexref{2612.09398v1}.

\bibitem{Par}
T. Peronvuo,
\emph{How much faster can independent walks cover a graph?},
preprint (2026). \hexref{2612.09396v1}.

\bibitem{RSS}
N. Rivera, T. Sauerwald and J. Sylvester,
\emph{Multiple random walks on graphs: mixing few to cover many},
Combin. Probab. Comput. \textbf{32} (2023), 594--637.
\doi{10.1017/S0963548322000372}.

\bibitem{Roz}
V. Rozho\v{n},
\emph{The minimum stationary cover time of a reversible Markov chain},
preprint (2026). \hexref{2612.08277v1}.

\bibitem{leanRangeTail}
\leansource{RangeTail}{range and local times of reversible chains}
  {https://github.com/vltanh/network-science-open-questions/tree/165fda8fb2b3d5d420c3cd04bdc25cf7be69ca85/answers/packages/aldous1990.4-range/lean}

\end{thebibliography}
\end{document}